\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimax estimation from normalized non-isometric quantum encodings},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ket}[1]{|#1\rangle}
\title{Minimax estimation from normalized non-isometric quantum encodings}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{Revision 2}
\begin{document}
\maketitle
\begin{abstract}
A known injective linear encoding $W$ sends an unknown unit pure state $\psi$ to the normalized state $W\psi/\|W\psi\|$. Given $M$ independently prepared copies, we determine the minimax squared error for estimating $\langle\psi,O\psi\rangle$, where $O$ is a known Hermitian contraction. Uniformly over finite dimensions and encodings, the worst-observable risk is of order $\min\{1,\kappa/M\}$, with $\kappa$ the condition number of $W^\dagger W$. For each fixed encoding and observable we obtain the exact asymptotic risk coefficient, and its maximum over observables equals $\kappa$. A counting filter gives the finite-copy upper bound, two-state testing gives the lower bound, and a two-stage influence measurement attains the asymptotic coefficient. A Bayesian information argument covers arbitrary collective and biased estimators. The resource is the number of already prepared normalized copies, not the cost of preparing or implementing the encoding.
\end{abstract}

\section{The normalized copy experiment}
Let $W:\C^k\to\C^d$ be known and injective, with $2\le k\le d<\infty$. Put
\[
G=W^\dagger W,\qquad
\lambda_-=\lambda_{\min}(G),\quad
\lambda_+=\lambda_{\max}(G),\quad
\kappa=\lambda_+/\lambda_-.
\]
For an unknown unit vector $\psi\in\C^k$, the observer receives $M\ge1$ independent copies of
\[
\phi_\psi=\frac{W\psi}{\sqrt{s_\psi}},\qquad s_\psi=\langle\psi,G\psi\rangle.
\]
The observer wants to estimate $\mu_\psi=\langle\psi,O\psi\rangle$ for known $O=O^\dagger$ with operator norm $\|O\|\le1$. Define
\begin{equation}
R_M(W,O)=\inf_{\widehat\mu}\sup_{\|\psi\|=1}
\E_\psi(\widehat\mu-\mu_\psi)^2.
\label{eq:risk}
\end{equation}
The infimum includes arbitrary joint POVMs (positive operator-valued measures) on the $M$ copies, classical randomization and any estimator of their outcomes. The design can depend on $W,O,M$, but not on $\psi$. The copies are the only state-dependent quantum resource; in particular no coherent input-state preparation access or encoder success information is supplied.

Non-isometric codes have been studied in models of black-hole interior reconstruction \cite{akers,dewolfe1,dewolfe2}. Here we ask a narrower statistical question about a known injective restriction, independent of the implementation of the encoding. Normalization is significant: even exact inversion of the linear map does not immediately give an unbiased finite-sample observable. Our result instead identifies the operational squared-error cost. In particular it is invariant under positive rescalings of $W$.

\begin{theorem}\label{thm:main}
For every allowed $W$ and $M$,
\begin{equation}
\frac1{64}\min\{1,\kappa/M\}
\le\sup_{O=O^\dagger,\ \|O\|\le1}R_M(W,O)
\le2\min\{1,\kappa/M\}.
\label{eq:finite}
\end{equation}
For each fixed $W,O$,
\begin{equation}
\lim_{M\to\infty}M R_M(W,O)=v_*(W,O),
\label{eq:asymp}
\end{equation}
where the maximum is over all unit $\psi$ and
\begin{equation}
v_*(W,O)=\max_\psi s_\psi
\big\langle (O-\mu_\psi I)\psi,\,
G^{-1}(O-\mu_\psi I)\psi\big\rangle.
\label{eq:v}
\end{equation}
Furthermore, for each fixed $W$,
\begin{equation}
\lim_{M\to\infty}M\sup_{O=O^\dagger,\ \|O\|\le1}R_M(W,O)=\kappa.
\label{eq:worstasymp}
\end{equation}
\end{theorem}

The constants in \eqref{eq:finite} are absolute. Equations \eqref{eq:asymp}--\eqref{eq:worstasymp} keep $W$ and its finite dimension fixed. The finite-copy lower estimate is a worst-observable statement: a scalar $O$ is estimable with zero error.

\section{Reduction and finite-copy bounds}

Write $E=\operatorname{ran}W$, and let $V:E\to\C^k$ be the inverse of $W$ onto its range. Define on $E$
\[
A=V^\dagger OV,\qquad B=V^\dagger V.
\]
Then $B>0$, $-B\le A\le B$, and $VV^\dagger=G^{-1}$. For the received density matrix $\rho=\ket{\phi_\psi}\langle\phi_\psi|$, put $a=\tr(\rho A)$ and $b=\tr(\rho B)$. Since $V\phi_\psi=\psi/\sqrt{s_\psi}$, we have the exact identities
\begin{equation}
a=\frac{\mu_\psi}{s_\psi},\qquad
b=\frac{1}{s_\psi},\qquad
\mu_\psi=\frac{a}{b}.
\label{eq:ratio}
\end{equation}
The output pure rays exhaust the pure rays in $E$: given unit $\phi\in E$, choose $\psi=V\phi/\|V\phi\|$. These observations let us treat the statistical model as all pure states in $E$ with the nonlinear target \eqref{eq:ratio}. Replacing $a,b$ by empirical means in that identity would not by itself establish unbiasedness.

\subsection{Filter and success counting}
The map $K=\sqrt{\lambda_-}V:E\to\C^k$ is a contraction. If $O=\sum_j o_j P_j$ is its spectral resolution, a single-copy POVM has success effects $K^\dagger P_jK$ and failure effect $I_E-K^\dagger K$. Consequently a success occurs with probability
\begin{equation}
p_\psi=\frac{\lambda_-}{s_\psi}\ge\frac1\kappa,
\label{eq:p}
\end{equation}
and its conditional outcome $o_j$ has exactly the distribution of measuring $O$ on $\psi$. This realizes the inverse filter and readout without assuming that input states are otherwise available.

Measure all $M$ copies independently in this way, including failures in the budget. The success count $N$ is binomial with parameters $M,p_\psi$. Conditional on the success pattern, the successful values are independent, have mean $\mu_\psi$, and have variance at most one. Estimate by their sample mean when $N>0$ and by zero otherwise. Its risk is at most
\[
\E_\psi\left[\frac{\mathbf 1_{\{N>0\}}}{N}
+\mathbf 1_{\{N=0\}}\right]
\le2\E_\psi\frac1{N+1}
=\frac{2[1-(1-p_\psi)^{M+1}]}{(M+1)p_\psi}.
\]
Here the first quotient is defined as zero at $N=0$. The equality follows from integrating $(1-p_\psi+p_\psi x)^M$ from zero to one. By \eqref{eq:p}, this gives $R_M(W,O)\le 2\kappa/(M+1)$. The alternative zero estimator gives $R_M(W,O)\le1$. Together these prove the right side of \eqref{eq:finite}.

\subsection{Two-state lower bound for collective measurements}
Choose orthonormal eigenvectors $e_+,e_-$ of $G$ for $\lambda_+,\lambda_-$, respectively; any orthonormal pair suffices when $\kappa=1$. Let $O$ exchange this pair and vanish on its orthogonal complement. Put
\[
t^2=\frac1{64}\min\{1,\kappa/M\},\qquad
\psi_\pm=\sqrt{1-t^2}\,e_+\pm t e_-.
\]
The two target values are $\mu_\pm=\pm2t\sqrt{1-t^2}$. The normalized output vectors have overlap $1-2r$, where
\[
r=\frac{t^2}{\kappa(1-t^2)+t^2}.
\]
Because $Mt^2/\kappa\le 1/64$ and $1-t^2\ge63/64$, we have $Mr\le1/63$. For the two product densities, their trace distance (one half the trace norm of the difference) is
\[
D_M=\sqrt{1-(1-2r)^{2M}}\le2\sqrt{Mr}\le\frac{2}{\sqrt{63}}<\frac13 .
\]
The pure-density distance formula follows by diagonalizing the difference on the two-vector span, and the first inequality is Bernoulli's inequality.

Any estimator defines a sign test for these two inputs, with any fixed tie convention. A wrong sign costs squared error at least $4t^2(1-t^2)$. Any binary POVM test has equal-prior error probability at least $(1-D_M)/2$: the difference of its two acceptance probabilities is at most the trace of the positive part of the density difference, which equals $D_M$. Thus the supremum loss of any procedure is at least its two-state average loss, which satisfies
\[
2t^2(1-t^2)(1-D_M)\ge t^2,
\]
using $2(63/64)(2/3)>1$. The infimum over arbitrary joint procedures proves the left side of \eqref{eq:finite}. No separate-copy restriction was used for this lower bound.

\section{The asymptotically optimal readout}
\subsection{An influence observable}

For any density matrix $r$ on $E$, including mixed matrices, define
\begin{equation}
b_r=\tr(rB),\qquad \mu_r=\frac{\tr(rA)}{b_r},\qquad
L_r=\frac{A-\mu_r B}{b_r}.
\label{eq:influence}
\end{equation}
Note that $b_r\ge\lambda_{\min}(B)>0$ and $|\mu_r|\le1$ throughout the density set. At the true matrix $\rho$ of a pure output, $\tr(\rho L_\rho)=0$. Using \eqref{eq:ratio},
\[
L_\rho\phi_\psi=\sqrt{s_\psi}\,V^\dagger(O-\mu_\psi I)\psi.
\]
Its variance is therefore
\begin{equation}
v(\psi)=\tr(\rho L_\rho^2)=
s_\psi\big\langle (O-\mu_\psi I)\psi,
G^{-1}(O-\mu_\psi I)\psi\big\rangle.
\label{eq:localv}
\end{equation}
This is a functional gradient expressed as an observable; it is also the first derivative of the ratio in \eqref{eq:ratio}. We will need not just this local identity but a uniform procedure on the entire pure-state model.

\subsection{Uniform pilot estimate}

Fix $1/2<\alpha<1$ and use $n=\lfloor M^\alpha\rfloor$ copies for a preliminary estimate when $M$ is sufficiently large. Choose a real Hilbert--Schmidt orthonormal basis $F_1,\ldots,F_{k^2}$ of Hermitian matrices on $E$. Every member has operator norm at most one. Measure each $F_j$ on a separate block of $m=\lfloor n/k^2\rfloor$ copies; unused pilot copies are discarded. Form the linear estimate $\widetilde\rho$ from the resulting sample means as Hilbert--Schmidt coordinates.

For the centered outcomes $Z_i$ within one block, $|Z_i|\le2$ and $\E Z_i=0$. Independence gives
\[
\E\Big(\sum_{i=1}^m Z_i\Big)^4
=\sum_{i=1}^m \E Z_i^4+
6\sum_{i<j}\E Z_i^2\,\E Z_j^2
\le16m+48m(m-1).
\]
Thus the fourth moment of the sample mean error is $O(m^{-2})$ uniformly in the state. By $(\sum_{j=1}^{k^2}x_j^2)^2\le k^2\sum_j x_j^4$, the linear estimate satisfies
\[
\sup_\rho\E_\rho\|\widetilde\rho-\rho\|_\HS^4=O_k(n^{-2}).
\]
Project $\widetilde\rho$ metrically in Hilbert--Schmidt norm onto the closed convex set of density matrices on $E$ to obtain $r$. Such a projection is nonexpansive: the variational inequalities for projections $P(x),P(y)$ yield $\|P(x)-P(y)\|^2\le\langle P(x)-P(y),x-y\rangle$ by addition, and hence the norm bound. Since it fixes $\rho$, the previous bound holds after projection:
\begin{equation}
\sup_\rho\E_\rho\|r-\rho\|_\HS^4=O_k(n^{-2}),\qquad
\sup_\rho\E_\rho\|r-\rho\|_\HS=O_k(n^{-1/2}).
\label{eq:pilot}
\end{equation}
In particular no full-rank assumption on the unknown pure state is needed.

\subsection{One adaptive correction and its exact bias}

On the remaining $M-n$ independent copies, measure the Hermitian $L_r$ defined in \eqref{eq:influence}, with outcomes $X_i$. Use the raw estimate
\[
T=\mu_r+\frac1{M-n}\sum_{i=1}^{M-n}X_i,
\]
and clip it to $[-1,1]$. Conditional on $r$, the exact bias of the raw estimate is
\begin{equation}
\E_\rho[T\mid r]-\mu_\psi
=(\mu_\psi-\mu_r)\left(\frac b{b_r}-1\right).
\label{eq:bias}
\end{equation}
Indeed, the conditional expectation of $L_r$ is $(a-\mu_r b)/b_r$. The product in \eqref{eq:bias} is important when the pilot is mixed and the true state is pure: it needs no restriction to a small neighborhood of $\rho$.

All of $r\mapsto b_r,\mu_r,L_r$ are uniformly bounded and Lipschitz on the full density set, with constants depending on fixed $W,k$ but independent of $O$ with $\|O\|\le1$. To see this, trace pairing is bounded in Hilbert--Schmidt norm, $\|A\|\le\|B\|$, $|\mu_r|\le1$, and $b_r$ has a fixed strict lower bound. In the difference of any two ratios, expand the numerator difference and use
\[
|b_r^{-1}-b_{r'}^{-1}|\le
\lambda_{\min}(B)^{-2}|b_r-b_{r'}|.
\]
For \eqref{eq:bias} this gives an absolute conditional bias bound $C_W\|r-\rho\|_\HS^2$. Also,
\[
|\Var_\rho(L_r)-v(\psi)|\le C_W\|r-\rho\|_\HS,
\]
by expanding the difference of the squares $L_r^2,L_\rho^2$ and the difference of their squared means, using the stated uniform boundedness. We use $C_W$ for finite constants that may change from line to line and depend on the fixed encoding and dimension.

Apply conditional bias--variance decomposition and \eqref{eq:pilot}. Clipping cannot increase the loss since $\mu_\psi\in[-1,1]$. We obtain
\begin{equation}
R_M(W,O)\le
\frac{v_*(W,O)+C_W n^{-1/2}}{M-n}+C_W n^{-2}.
\label{eq:upper}
\end{equation}
Since $n=o(M)$ and $M/n^2\to0$, this proves the limsup in \eqref{eq:asymp}; it is uniform over the norm ball in $O$ at each fixed $W$. The construction uses single-copy measurements and one adaptive choice after the pilot.

\section{The sharp asymptotic lower bound}
A locally unbiased Cram\'er--Rao bound alone would not establish the global minimax lower bound for possibly biased collective procedures. We instead give an exact Bayesian inequality along a legal pure-state curve.

Fix any pure $\phi=\phi_\psi$ with $v=v(\psi)>0$. Put $u=L_\rho\phi/\sqrt v$. The zero mean and variance identities give $\langle\phi,u\rangle=0$ and $\|u\|=1$. Thus
\[
\phi_t=\cos t\,\phi+\sin t\,u
\]
is normalized and satisfies $\langle\phi_t,\dot\phi_t\rangle=0$, $\|\dot\phi_t\|=1$. Every vector along the curve belongs to the legal output model. Differentiating the ratio \eqref{eq:ratio} yields
\begin{equation}
\mu'(0)=2\operatorname{Re}\langle u,L_\rho\phi\rangle=2\sqrt v,
\label{eq:deriv}
\end{equation}
where $\mu(t)$ denotes the target for $\phi_t$.

\subsection{Information of every joint POVM}
On the $M$-copy space define $\Phi_t=\phi_t^{\otimes M}$. The derivative is a sum of $M$ mutually orthogonal unit vectors, because $\langle\phi_t,\dot\phi_t\rangle=0$. Hence $\|\dot\Phi_t\|^2=M$.

Any joint POVM on an arbitrary measurable outcome space can be compressed to $E^{\otimes M}$. For its effect measure $\Pi$, the trace measure $\nu(S)=\tr\Pi(S)$ is finite and dominates every matrix entry. The finite-dimensional, entrywise Radon--Nikodym derivative $D(x)$ satisfies $D\ge0$, $\tr D=1$ almost everywhere, and $\int D\,d\nu=I$. Positivity follows by testing a countable dense set of vectors in the quadratic form; the other identities follow by taking the trace and integrating the matrix entries. In particular $D\le I$ a.e. This treatment covers both discrete outcomes and arbitrary measurable outcome spaces.

The density and its derivative are
\[
p_t(x)=\langle\Phi_t,D(x)\Phi_t\rangle,\qquad
p'_t(x)=2\operatorname{Re}\langle\dot\Phi_t,D(x)\Phi_t\rangle .
\]
Positivity and Cauchy--Schwarz give
\[
|p'_t(x)|^2\le4p_t(x)\langle\dot\Phi_t,D(x)\dot\Phi_t\rangle.
\]
If $p_t=0$, then $D^{1/2}\Phi_t=0$, and thus $p'_t=0$ as well. With the score quotient defined to be zero on this set, the classical information obeys
\begin{equation}
I_M(t)=\int_{p_t>0}\frac{|p'_t|^2}{p_t}\,d\nu\le
4\|\dot\Phi_t\|^2=4M.
\label{eq:fisher}
\end{equation}
A randomized or adaptive procedure on the copies has an overall POVM and is included in this inequality.

\subsection{A prior bound without unbiasedness}
For fixed $h>0$ choose the normalized prior
\[
\pi_h(t)=\frac{15}{16h^5}(h^2-t^2)^2\,\mathbf 1_{\{|t|<h\}},
\qquad
I(\pi_h)=\int_{-h}^h\frac{|\pi_h'|^2}{\pi_h}\,dt=\frac{10}{h^2}.
\]
The density vanishes at the endpoints. Let $T(x)$ be the estimator, clipped to $[-1,1]$, and let $J=\pi_h p_t$ be the joint density. Integration by parts gives
\begin{equation}
\int_{-h}^h\!\int (T(x)-\mu(t))\partial_t J(t,x)\,d\nu(x)dt
=\int_{-h}^h\mu'(t)\pi_h(t)\,dt.
\label{eq:ibp}
\end{equation}
For each fixed $M$ the path and derivatives of $p_t$ are bounded against the finite trace measure, justifying the differentiation and integration. There is no boundary term. The derivative of $J$ vanishes a.e. on its zero set, by the prior's form and the corresponding fact for $p_t$. Expanding the square on the positive set gives
\[
\int\!\int\frac{|\partial_t J|^2}{J}\,d\nu\,dt
=I(\pi_h)+\int_{-h}^h \pi_h(t)I_M(t)\,dt
\le\frac{10}{h^2}+4M.
\]
The cross term is zero since $\int p'_t\,d\nu=0$; zeros do not change this identity, and the finite information bounds justify the integrals.

Weighted Cauchy--Schwarz in \eqref{eq:ibp} now lower bounds the Bayes risk by
\begin{equation}
\int\!\int (T-\mu(t))^2 J\,d\nu\,dt
\ge
\frac{[\int_{-h}^h \mu'(t)\pi_h(t)dt]^2}{10/h^2+4M}.
\label{eq:bayes}
\end{equation}
Clipping decreases risk, so this lower bound also holds for unbounded estimators. The worst-case risk dominates the Bayes risk along this legal curve, and the right side is independent of the POVM. Taking the infimum over all procedures and then $\liminf_{M\to\infty}$ after multiplication by $M$, at fixed $h$, yields a lower bound of one quarter the squared prior mean derivative. Finally let $h\downarrow0$. Continuity and \eqref{eq:deriv} give
\[
\liminf_{M\to\infty}M R_M(W,O)\ge v.
\]
The order of limits matters; no unbiasedness or local minimizer is needed. Maximize over the compact unit sphere to obtain the lower bound of \eqref{eq:asymp} when $v_*>0$. If $v_*=0$, positivity of $G^{-1}$ implies $(O-\mu_\psi I)\psi=0$ for every unit $\psi$. Taking superpositions of eigenvectors implies that $O$ is scalar. Its risk is zero identically, proving \eqref{eq:asymp} in the remaining case.

\section{Worst observable, interpretation, and scope}
For every state and allowed observable,
\[
v(\psi)\le\kappa\|(O-\mu_\psi I)\psi\|^2
=\kappa(\langle O^2\rangle_\psi-\mu_\psi^2)\le\kappa.
\]
For the exchange observable in the finite-copy lower bound, take $\psi=e_+$. Then $\mu_\psi=0$ and $O\psi=e_-$, so $v(\psi)=\lambda_+/\lambda_-=\kappa$. Equation \eqref{eq:upper} is uniform in $O$ for fixed $W$, permitting the supremum before the limit; the one fixed exchange observable supplies the converse. This proves \eqref{eq:worstasymp}, also when $\kappa=1$.

The asymptotic coefficient expresses the directional amplification of the target gradient under normalized inverse encoding, rather than a worst-case bound obtained by independently amplifying numerator and denominator errors. For an isometry up to scale, $G=cI$, the coefficient reduces to the maximal variance of $O$. A scalar observable remains exactly recoverable. For non-isometric encodings some observables can be easier than the worst exchange observable; the condition number alone is not a per-observable characterization. The finite-copy statement nevertheless controls the worst observable uniformly, without invoking an asymptotic regime.

The use of a functional gradient to construct an influence observable is part of quantum semiparametric estimation theory \cite[Sec.~III.4, Thms.~1 and 3]{tsang}. In the present scalar problem the explicit gradient \eqref{eq:influence}, global mixed-pilot error control, and Bayesian lower bound give a uniform minimax theorem on the compact pure-state model, in addition to the finite-copy conditioning law. This is not a new general information bound. Collective estimation of pure states also has a substantial prior literature, including \cite{gill}; our loss is for the single specified nonlinear functional.

The non-isometric reconstruction literature concerns genuine physical and computational questions absent from our contract. In particular, the distinctions between subspace-dependent reconstruction and actual interior measurements in \cite[Secs.~5.4 and 6]{akers}, and between dynamically generated and generic states in \cite[Sec.~3.3]{dewolfe1} and \cite[Secs.~3.2 and 4.2--4.3]{dewolfe2}, do not imply the fixed injectivity assumed here. We have not addressed rank-deficient maps, the probability of producing the original normalized encoding, coherent access to preparations, circuit complexity, or gravity. No assertion of unbiasedness of a finite-sample ratio or optimality of any particular regularization is made.

\paragraph{AI assistance and data.} ChatGPT extensively assisted mathematical research, proof development, adversarial checking and manuscript preparation under the author's direction. The stated results are analytic; the associated source archive includes exact arithmetic diagnostics; the checked research records are retained separately. No experimental or proprietary data are required. The author can be contacted at \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.


\clearpage
\begin{thebibliography}{9}
\bibitem{akers}
C. Akers, N. Engelhardt, D. Harlow, G. Penington and S. Vardhan,
\emph{The black hole interior from non-isometric codes and complexity},
\href{https://arxiv.org/abs/2207.06536}{arXiv:2207.06536} (2022).
\bibitem{dewolfe1}
O. DeWolfe and K. Higginbotham,
\emph{Non-isometric codes for the black hole interior from fundamental and effective dynamics},
\href{https://arxiv.org/abs/2304.12345}{arXiv:2304.12345} (2023).
\bibitem{dewolfe2}
O. DeWolfe and K. Higginbotham,
\emph{Bulk reconstruction and non-isometry in the backwards-forwards holographic black hole map},
\href{https://arxiv.org/abs/2311.12921}{arXiv:2311.12921} (2023).
\bibitem{tsang}
M. Tsang, F. Albarelli and A. Datta,
\emph{Quantum Semiparametric Estimation},
Phys. Rev. X \textbf{10}, 031023 (2020),
\href{https://doi.org/10.1103/PhysRevX.10.031023}{doi:10.1103/PhysRevX.10.031023}.
\bibitem{gill}
R. D. Gill and S. Massar,
\emph{State estimation for large ensembles},
Phys. Rev. A \textbf{61}, 042312 (2000),
\href{https://arxiv.org/abs/quant-ph/9902063}{arXiv:quant-ph/9902063}.
\end{thebibliography}
\end{document}